\documentclass[10pt,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=26mm,headheight=14pt,headsep=16pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,tabularx,array,graphicx,xcolor,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{microtype}
\definecolor{Blue}{HTML}{245488}
\definecolor{Teal}{HTML}{00766D}
\definecolor{Ochre}{HTML}{B54A27}
\definecolor{Ink}{HTML}{26394D}
\usepackage[colorlinks=true,linkcolor=Blue,citecolor=Teal,urlcolor=Blue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Eren Ercan}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}

\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}

\newcommand{\T}{\mathsf T}

\DeclareMathOperator{\Lam}{Lam}
\newcommand{\credit}{\author{Eren Ercan}\email{eren321@gmail.com}\date{27 December 2026}}
\newcommand{\opening}{\maketitle\tableofcontents\medskip}
\newenvironment{results}{\par\begingroup\small\noindent\begin{tabular*}{\linewidth}{@{}p{.225\linewidth}@{\extracolsep{\fill}}p{.65\linewidth}r@{}}\toprule Setting & Conclusion & Result\\\midrule}{\bottomrule\end{tabular*}\par\endgroup\medskip}
\tikzset{>=Latex,every node/.style={font=\small},dot/.style={circle,fill=Ink,inner sep=1.9pt}}

\title[The Jackson--Owen lower bound]{The Jackson--Owen lower bound holds over the reals}
\hypersetup{pdftitle={The Jackson-Owen lower bound holds over the reals}}
\credit
\hypersetup{pdftitle={The Jackson-Owen lower bound holds over the reals},pdfauthor={Eren Ercan}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\begin{document}
\begin{abstract}
Every Laman graph on $n\ge3$ vertices admits an open set of positive lengths with at least $2^{n-3}$ pairwise noncongruent real Euclidean realisations. They can all be taken arbitrarily close to one collinear placement. This proves the Jackson--Owen conjecture for the complex count and gives the sharp bound over the reals. We choose a binary tree along a Henneberg construction so that the quadratic equations for a transverse motion tend to independent squares. A second proof uses null lines in three-space. The local multiplicity at a generic line placement with an edge fixed is $2^{n-2}$. The same conclusions hold on the sphere and in the hyperbolic plane. In any dimension each independent infinitesimal flex at an isolated placement doubles a local lower bound for multiplicity.
\end{abstract}
\opening
\begin{results}
Plane & At least $2^{n-3}$ real classes for every Laman graph & \ref{main}\\
Binary trees & A construction by the two Henneberg moves & \ref{tree}\\
Quadrics & All sign choices lift near one line placement & \ref{smooth}\\
Null lines & A prescribed generic null projection forces collinearity & \ref{null}\\
Line placements & A criterion for second-order rigidity over $\C$ & \ref{criterion}\\
Local degree & A quadratic complete intersection of length $2^{n-2}$ & \ref{length}\\
Any dimension & A factor of two per infinitesimal flex & \ref{weighted}\\
Space forms & Sphere, hyperbolic plane and iterated cones & \ref{sphere}\\
\end{results}
\section{A singular realisation with high multiplicity}
A simple graph $G=(V,E)$ is a Laman graph if $|E|=2n-3$, where $n=|V|\ge2$, and every $k\ge2$ vertices span at most $2k-3$ edges. These are the minimally rigid graphs in the plane \cite{L}. Write $c_2(G)$ for the number of complex placements with generic prescribed squared edge lengths, modulo translations and the full complex orthogonal group. The squared length is $X^2+Y^2$, with no conjugation. We write $\Lam(G)$ for the count with one directed edge fixed, so $\Lam(G)=2c_2(G)$ for $n\ge3$.
\begin{theorem}\label{main}
Every Laman graph on $n\ge3$ vertices admits a nonempty open set of positive squared lengths with at least $2^{n-3}$ pairwise noncongruent real plane realisations. All these realisations can be taken within any prescribed neighbourhood of a common collinear placement, and in particular with the same order of projection along the line. Consequently
\[
                 c_2(G)\ge 2^{n-3}.
\]
Equality holds for every graph obtained from an edge by repeatedly adding a vertex adjacent to two earlier vertices.
\end{theorem}
The inequality for the complex count is Conjecture 10.3 of Jackson and Owen \cite{JO}, also stated as Conjecture 5.12 of \cite{C}. Jackson and Owen proved the bound for planar graphs and obtained equality for their class of quadratically solvable constructions. A three-neighbour Henneberg move need not double the whole count, as their discussion of Conjecture 10.3 anticipates. We double the number of nearby real solutions by choosing the line placement afresh. Tropical expressions for the degree are given in \cite{Cap,C}. The proof below locates the entire lower bound over one real length vector.

Put vertex $i$ at $(x_i,0)$, with the $x_i$ algebraically independent over $\Q$. For a vector $f$ on the vertices write $f_e=f_j-f_i$ on an oriented edge $ij$. A transverse displacement $ty_i$ and a longitudinal correction $-t^2z_i/2$ change the squared lengths at order two by
\begin{equation}\label{second}
 (x_e-t^2 z_e/2)^2+t^2 y_e^2-x_e^2
          =t^2(y_e^2-x_ez_e)+t^4 z_e^2/4 .
\end{equation}
Thus extending a first-order motion through order two asks for a placement $(x,y,z)$ in three-space whose edges are null for $XZ-Y^2$. The projection $X$ is special. Its kernel is tangent to the null cone. On a noncollinear configuration there are four independent parameters of motion preserving the projection.

\begin{theorem}\label{null}
Let $G$ be Laman and let $x$ be as above. If $y,z\in\C^V$ satisfy $x_e z_e=y_e^2$ on $E$, then for constants $a,b,c$ one has
\[
             y_i=ax_i+b,\qquad z_i=a^2x_i+c \qquad (i\in V).
\]
\end{theorem}

\section{A real smoothing by successive separations}
A rooted binary tree on the vertices gives one split at each internal node $S$. Choose a left and a right child. Let $S(i,j)$ be the first common ancestor of $i,j$ and let $\sigma_{ij}=1$ if $i$ lies on its left and $j$ on its right, and $-1$ otherwise. Put a scalar $h_S$ at every internal node except that $h_{\rm root}=0$. Introduce vertex values $z$ modulo constants. On every ordered pair, including nonedges, define
\[
     r_{ij}=z_j-z_i-\sigma_{ij}h_{S(i,j)}=-r_{ji}.
\]
There are $2n-3$ free variables. We want the edge values $r_{ij}$ to be coordinates on this space. This is the choice that will let every transverse variable take both signs independently.

\begin{lemma}\label{tree}
Every Laman graph admits a binary tree for which the map $(z,h)\mapsto (r_{ij})_{ij\in E}$ is invertible. One may construct the tree along any Henneberg construction, over any field of characteristic different from two.
\end{lemma}
\begin{proof}
Use the Henneberg construction of Laman graphs \cite{L,JO}. The initial edge works. Insert a new vertex $v$ as sibling of an old leaf $i$, keeping all other splits. On the old vertices nothing changes. The new variable $h_{\{i,v\}}$ occurs only at $iv$, where it can be determined last. For $j\ne i,v$ one has
\begin{equation}\label{sibling}
              r_{vj}=r_{ij}-(z_v-z_i).
\end{equation}
For a two-neighbour addition use either neighbour as $i$. Vanishing on old edges kills the old variables. The other new edge determines $z_v-z_i$, which proves injectivity.

For a three-neighbour addition let $ab$ be the removed edge and $c$ the third neighbour. On the old vertices vanishing on all retained edges leaves one free parameter $r_{ab}$. Evaluate the old variables at $r_{ab}=1$. If we insert beside $i\in\{a,b,c\}$, the two other new edges can both have zero residual only if $r_{ij}=r_{ik}$ for the two remaining neighbours $j,k$, by \eqref{sibling}. Failure at every choice would imply
\[
          r_{ac}=r_{ab}=1,\qquad r_{bc}=r_{ba}=-1,\qquad r_{ca}=r_{cb},
\]
which is impossible. Choose a leaf giving unequal residuals. By linearity the new equations force $r_{ab}=0$, and the remaining variables vanish as before.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}
\node[dot,label=left:$a$](a)at(0,2.65){};
\node[dot,label=right:$b$](b)at(3,2.65){};
\node[dot,label=below:$c$](c)at(1.5,0){};
\draw[Blue,very thick,->](a)--node[above]{$1$}(b);
\draw[Ochre,thick,dashed,->](a)--node[left]{$r_{ac}$}(c);
\draw[Ochre,thick,dashed,->](b)--node[right]{$r_{bc}$}(c);
\node at (1.5,-.98){Old residuals};
\end{scope}
\begin{scope}[shift={(5.45,0)}]
\node[dot,label=below:$a$](a)at(0,0){};
\node[dot,label=below:$v$](v)at(1,0){};
\node[dot,label=below:$b$](b)at(2,0){};
\node[dot,label=below:$c$](c)at(3,0){};
\draw[Blue,thick](a)--(.5,1)--(v);
\draw[thick](.5,1)--(1.25,1.95)--(b);
\draw[thick](1.25,1.95)--(2.1,2.8)--(c);
\node at(1.5,-.98){Insert beside $a$};
\end{scope}
\begin{scope}[shift={(10.14,0)}]
\node[dot,label=above:$v$](v)at(1.65,2.66){};
\node[dot,label=left:$a$](a)at(.06,.65){};
\node[dot,label=below:$b$](b)at(1.65,0){};
\node[dot,label=right:$c$](c)at(3.24,.65){};
\draw[Blue,very thick](v)--node[left]{$h_{av}$}(a);
\draw[Teal,thick](v)--(b);
\draw[Teal,thick](v)--(c);
\node at(1.65,-.98){Works if $1\ne r_{ac}$};
\end{scope}
\end{tikzpicture}
\caption{The three-neighbour step. Delete $ab$ and make its residual one. Placing $v$ beside $a$ in the tree makes the equations at $vb$ and $vc$ prescribe $z_v-z_a$ twice. A disagreement kills the old freedom. Skew symmetry forces a disagreement at one of the three choices.}
\end{figure}

Choose a spanning tree of the graph and let $\pi$ take edge values to their signed sums around the fundamental cycles. Its kernel is the space of vertex differences. Lemma~\ref{tree} means that
\[
       B\colon h\longmapsto\pi\big((\sigma_{ij}h_{S(i,j)})_{ij\in E}\big)
\]
is invertible. Let $Q_x(y)=\pi((y_e^2/x_e)_e)$. It is unchanged by adding an affine function of $x$ to $y$. Indeed the extra terms $2a y_e+a^2 x_e$ are differences. Choose a graph edge $12$ across the root split, which exists by connectedness, and set $y_1=y_2=0$.
\begin{theorem}\label{smooth}
On a nonempty open set of real $x$ with distinct entries the only complex zero of $Q_x$ is zero in this slice. There is a real $b$ such that $Q_x(y)=b$ has $2^{n-2}$ simple real solutions.
\end{theorem}
\begin{proof}
Give the root depth zero. For $0<t<1$ put $x_i$ equal to the sum of $t^{2d(S)}$ over the internal nodes $S$ at which the path to $i$ takes the right child, where $d(S)$ is depth. Form $y_i$ by the same rule with offsets $t^{d(S)}v_S$ at nonroot nodes. Choose the root offset to make $y_1=y_2$ and subtract the common value. That offset is $O(t)$ for bounded $v$. For fixed $t>0$ the $v_S$ give linear coordinates on the slice. Indeed one reads the offsets by taking differences between the two leaves obtained by turning left at every subsequent split.

For $S=S(i,j)$ of depth $d\ge1$ the first differing terms give
\[
 x_j-x_i=\sigma_{ij}t^{2d}(1+O(t^2)),\qquad
 y_j-y_i=\sigma_{ij}t^d(v_S+O(t)).
\]
At the root the quotient $y_e^2/x_e$ is $O(t^2)$. Thus, coefficientwise in $v$,
\[
                   B^{-1}Q_x(y(v))=(v_S^2)_S+O(t).
\]
The coefficients extend analytically across zero. The limiting homogeneous map has no zero on the complex unit sphere, so the same holds for all small positive $t$. At target $b=B\mathbf1$ the limiting preimages are the sign vectors. Each continues as a simple real point. B\'ezout gives the total count since there are no solutions at infinity. The conclusions persist for $x$ in an open neighbourhood.
\end{proof}

This proves the null-line assertion for generic $x$ as well. The system having a nonzero zero is a closed algebraic condition after clearing denominators and projecting the projective $y$-space. We give an independent incidence proof, which explains the role of the tangent projection without choosing a construction of the graph.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}[shift={(0,0)}]
\draw[->,gray](-.35,0)--(5.8,0) node[right]{$X$};
\draw[->,gray](.1,-.32)--(.1,3.54) node[above]{$Y$};
\draw[thick,Blue] (.45,.45)--(5.55,2.75);
\foreach \a/\name/\b in {1/1/.30,2.35/2/.6375,3.55/3/.9375,5/4/1.30}{
 \pgfmathsetmacro{\yy}{.45+(\a-.45)*2.3/5.1}
 \draw[densely dotted] (\a,0) node[below]{$x_{\name}$}--(\a,\yy);
 \node[dot] at (\a,\yy){};
 \draw[->,thick,Ochre] (\a,\yy)--(\a,{\yy+\b});
}
\node[align=center] at (2.85,-1.08) {$\delta y_i-s\delta x_i=B+x_iD$\\[-1pt]$\sum b_i=\sum x_i b_i=0$};
\end{scope}
\draw[gray!50] (6.85,-1.52)--(6.85,3.82);
\begin{scope}[shift={(8.3,.2)}]
\draw[->,gray](-.7,0)--(5.45,0) node[right]{$s$};
\draw[->,gray](2.2,-.29)--(2.2,3.35);
\draw[thick,Teal,domain=-1.77:1.77,samples=50] plot ({2.2+1.38*\x},{\x*\x});
\draw[thick,Ochre,domain=-1.82:.12] plot ({2.2+1.38*\x},{-1.4*\x-.49});
\node[dot,label=left:{$d(s)$}] (p) at (1.234,.49){};
\node[dot,label=right:{$d(t)$}] (q) at (3.994,1.69){};
\draw[dashed,Blue] (p)--(q);
\node[Ochre] at (-.44,1.56){$d'(s)$};
\node[Teal] at (3.4,3.1){$Z=s^2$};
\node[align=center] at (2.38,-1.31) {$n(s)d(t)=(s-t)^2$\\[-1pt]$n(s)d'(s)=0$};
\end{scope}
\end{tikzpicture}
\caption{A null line with four marked points and the conic of directions in $X=1$. On the left a change of intercept and slope gives the affine part of the displacement. On the right the tangent misses every other point of the conic. Thus a conormal supported on two lines at one vertex has to use the slope condition on both.}
\label{fig:stress}
\end{figure}

\section{The conditions imposed by a null line}
Write $P_i=(x_i,y_i,z_i)$ and $d(s)=(1,s,s^2)$. Since the $x_i$ are distinct, each edge lies on a unique affine line of direction $d(s)$ for a finite $s$. Group the edges according to their lines, keeping all their endpoints. Distinct lines meet in at most one point. In particular the slopes of the lines at a vertex are distinct.

For one group with marked set $L$ of size $k\ge2$, the condition on the points is
\begin{equation}\label{line}
          P_i=(x_i,b+s x_i,c+s^2x_i)\qquad (i\in L).
\end{equation}
The parameters $s,b,c$ can be read from two distinct marked points. On the open set of distinct first coordinates this is a smooth condition of codimension $2k-3$. A conormal is a tuple of covectors $h_i$ that annihilates every first variation of \eqref{line}. Set
\[
 n(s)=(s^2,-2s,1),\qquad m(s)=(-s,1,0).
\]
Both annihilate $d(s)$, while $n(s)d'(s)=0$ and $m(s)d'(s)=1$. Varying the $x_i$ first and then $b,c,s$ gives
\begin{equation}\label{stress}
 h_i=a_i n(s)+b_i m(s),\qquad
 \sum_{i\in L}a_i=\sum_{i\in L}b_i=\sum_{i\in L}x_i b_i=0.
\end{equation}
In particular, if only two entries are nonzero, both are multiples of $n(s)$.

\begin{lemma}\label{independent}
Suppose that every Laman graph on a proper subset of the marked points, all of whose edges are null, lies on one null line. Then the conditions \eqref{line} for the distinct edge lines have independent differentials.
\end{lemma}
\begin{proof}
A dependence gives one conormal per line, extended by zero, whose sum at every vertex vanishes. Retain only nonzero entries. Write $k_L$ for their number on each retained line and $S$ for the union of their supports. Each $k_L$ is at least two. Count $2k_L-3$ units on a line, divided equally among its retained vertices. A two-point line contributes $1/2$ at each vertex and every longer line contributes at least one.

Each vertex receives at least two units. Indeed, two nonzero entries at a vertex must cancel. If one is proportional to $n(s)$, cancellation is impossible because the other annihilates $d(t)$ and $n(s)d(t)=(s-t)^2\ne0$. Thus both come from longer lines. With three entries, three two-point lines are impossible by the Vandermonde determinant of the $n(s)$. With four or more entries the assertion follows by addition. Consequently
\begin{equation}\label{capacity}
          M=\sum_L(2k_L-3)\ge 2|S|.
\end{equation}

On each retained set choose any Laman graph, for instance a fan of triangles on a common edge. All its edges are null and the chosen edge sets are disjoint. If $S=V$, first remove one vertex as follows. Removing an incidence costs one edge for $k_L=2$ and two for $k_L\ge3$, since we may choose the graphs afresh. The sum of costs over vertices is at most $2M$, because $2k\le 2(2k-3)$ for $k\ge3$. With $M=2n+u$ some vertex costs at most $4+2u/n\le4+u$. After its removal the new graphs have at least $2n-4$ edges on $n-1$ vertices.

We now have more than $2|S'|-3$ edges on a proper set $S'$ in either case. Take a smallest vertex subset violating sparsity, and keep $2k-3$ edges on its $k$ vertices. They form a Laman graph. The hypothesis forces all $k$ points onto a single null line. Every chosen edge on these points, including the discarded ones, then belongs to that line by uniqueness. This contradicts sparsity of the graph chosen there.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{null}]
The assertion holds for two vertices. Assume it for smaller Laman graphs. Every subset of the $x_i$ remains algebraically independent, so Lemma~\ref{independent} applies even to null pairs outside $E$. Each original line on $k$ points contains at most $2k-3$ edges by sparsity. The incidence locus for this grouping therefore has local dimension
\[
                    3n-\sum_L(2|L|-3)\le n+3 .
\]
The equations are defined over $\Q$ after eliminating the line parameters by \eqref{line}. Thus the transcendence degree of the coordinates of the placement is at most $n+3$.

If $y$ is affine in $x$, connectedness gives the conclusion for $z$. Otherwise the transformations
\begin{equation}\label{action}
 y\longmapsto \lambda y+a x+b,\qquad
 z\longmapsto \lambda^2 z+2a\lambda y+a^2x+c,\qquad \lambda\ne0
\end{equation}
preserve the grouping and the first coordinates. Take the four parameters algebraically independent over the coordinates. From the transformed $y$ and the original points one recovers $\lambda,a,b$ since $1,x,y$ are independent. The transformed $z$ gives $c$. The dimension bound applies also at the transformed point. Its new $y,z$ have transcendence degree four over the original coordinates and hence at least four over $\Q(x)$. Together with the $n$ first coordinates this contradicts the bound $n+3$.
\end{proof}

\section{Quadratic equations for the transverse motion}
Use an edge $12$ and a spanning tree $T$ containing it. Changing the cycle basis amounts to an invertible change of target. For each chord $e$ let $C_e$ be its fundamental cycle oriented along the chord. A sum around a cycle uses the orientation signs $\epsilon_{ef}$. On $y_1=y_2=0$ put
\begin{equation}\label{quadrics}
 Q_e(y)=\sum_{f\in C_e}\epsilon_{ef}\frac{y_f^2}{x_f}.
\end{equation}
The vanishing of these sums says that the values $y_f^2/x_f$ are the differences of a vertex function $z$. By Theorem~\ref{null} the only common zero for a Laman graph is zero.

\begin{corollary}\label{criterion}
For a connected graph on at least two vertices, a generic placement on a line is second-order rigid over $\C$ in the plane if and only if the graph contains a spanning Laman graph.
\end{corollary}
\begin{proof}
A first derivative preserving all lengths has constant longitudinal coordinate. After removing infinitesimal rigid motions we can set this coordinate and $y_1,y_2$ to zero. Equation \eqref{second} proves sufficiency. For necessity take a maximal sparse subgraph. It is connected since an edge joining components preserves sparsity. If it has fewer than $2n-3$ edges, \eqref{quadrics} for this subgraph gives fewer than $n-2$ homogeneous equations in $n-2$ variables, so it has a nonzero complex solution. Choose $12$ in the subgraph. For each omitted edge, adding it violates sparsity on a tight set containing its ends. Theorem~\ref{null} on that set gives the omitted equation with the same $z$. Thus the motion extends through order two on the full graph.
\end{proof}

\begin{theorem}\label{length}
For a Laman graph, with the endpoints of $12$ fixed, the local algebra of the squared-length fibre at the line placement has associated graded algebra
\[
     \C[y_3,\ldots,y_n]/(Q_e:e\notin T).
\]
Its Hilbert series is $(1+t)^{n-2}$. The local multiplicity is $2^{n-2}$.
\end{theorem}
\begin{proof}
Use the positions $(x_i+u_i,y_i)$ with $u_1=u_2=y_1=y_2=0$. The tree equations other than $12$ solve for the $u_i$ by the implicit function theorem. Indeed their linear parts are $2x_f u_f$, independent by the tree. On that solution
\[
                 u_f=-y_f^2/(2x_f)+O(\|y\|^4) \quad (f\in T).
\]
Summing along the tree path, each remaining length error divided by $x_e$ has initial term $Q_e$. The $n-2$ quadrics have only the origin as a common zero, hence are a homogeneous system of parameters in a polynomial ring and form a regular sequence. For clarity, if the lowest terms in a combination of the length errors cancel, the relation among the quadrics is a sum of Koszul relations. Subtract the corresponding relations between the full errors from the coefficients. This raises the least order and iterating up to the order of the combination proves that its initial form belongs to the quadratic ideal. This gives the asserted graded algebra. Multiplication by each quadric multiplies the Hilbert series by $1-t^2$, giving the formula.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Take the real $x$ and $b$ of Theorem~\ref{smooth} in the indicated cycle basis. Prescribe at the chords squared-length errors $\varepsilon^2 x_e b_e$ and keep the tree lengths. Substitute $y=\varepsilon v$ and divide by $\varepsilon^2$ after the elimination above. At zero the system is $Q_x(v)=b$. Its $2^{n-2}$ simple real solutions persist for small positive $\varepsilon$. So do the strict inequalities between projected coordinates. Every original squared length is positive. These solutions persist under independent real perturbation of all squared lengths, including the fixed edge length by varying its second endpoint along the axis. Reflection in the axis acts freely on these noncollinear placements. This gives at least $2^{n-3}$ full congruence classes, and an open set meets the generic complex count locus. Adding a vertex joined to two previous ones doubles the generic count with one edge fixed by intersecting two circles. This proves sharpness.
\end{proof}

The same proof localises the degree. On a small sphere around $y=0$ the norm of the quadratic part is bounded below by a positive constant times $\|y\|^2$. Deforming away the higher terms keeps the boundary free of zeros. Hence for sufficiently close regular data precisely $2^{n-2}$ points remain in this neighbourhood, by the local topological degree of a holomorphic map. For instance, of the $24$ pinned realisations of the triangular prism for generic data, $16$ lie near the line placement as the data tend to its squared lengths.

\section{The contribution of each isolated realisation}
Jackson and Owen \cite[Theorem 5.7]{JO} use multiplicity to count singular noncollinear rigid realisations twice in a lower bound. For the corresponding polynomial-map bound see Dewar, Nixon and Smith \cite[Lemma 4.6]{DNS}. Each additional infinitesimal flex forces a further doubling. We state the estimate in arbitrary dimension, since the role of a hyperplane is the same there.

Let $G$ be minimally rigid on $n\ge d+1$ vertices in dimension $d\ge2$, and let $c_d(G)$ denote its generic complex count up to all congruences. At fixed complex squared lengths take the isolated classes whose affine span is either full or a nondegenerate hyperplane. Let $f(p)$ be the dimension of the space of infinitesimal flexes modulo infinitesimal isometries and let $e(p)=1$ in the hyperplane case and $0$ otherwise.
\begin{theorem}\label{weighted}
Over the indicated classes at any one length vector,
\[
                c_d(G)\ \ge\ \sum_{[p]} 2^{f(p)-e(p)}.
\]
In particular one isolated realisation in a nondegenerate hyperplane forces $c_d(G)\ge 2^{n-d-1}$. In the plane the estimate applies to every isolated class whenever some prescribed squared length is nonzero.
\end{theorem}
\begin{proof}
We detail the local quotient because reflection affects the estimate. At each placement use $d-1$ independent linear combinations of the differences from a fixed vertex spanning a nondegenerate $(d-1)$-plane. After a fixed change of combinations their successive Gram minors are nonzero. Translate the vertex to the origin and use complex orthogonal transformations to put the combinations in triangular form in the first $d-1$ coordinates. Choose local square roots for the successive diagonal entries. Gram--Schmidt then gives a smooth analytic slice of codimension $d(d+1)/2$. Only reflection in the last coordinate remains. At full span the class has two distinct representatives in this slice, and in the hyperplane case one. Different classes are distinguished by complete pair distances, since a nondegenerate span is determined up to isometry by its Gram data.

The remaining variables and the equations are equal in number. Eliminate independent linear parts analytically. At an isolated representative the local quotient now has finite length $L$ and takes the form $R/I$ in a power series ring on $f=f(p)$ variables, with $I$ generated by $f$ series of order at least two. For $f=0$ one has $L=1$. Otherwise, writing $\mathfrak m$ for the maximal ideal, we have
\[
 \binom{2k+f-1}{f}=\dim R/\mathfrak m^{2k}
 \ \le\ \dim R/I^k\ \le\ L\binom{k+f-1}{f}.
\]
Indeed $I^j/I^{j+1}$ is generated over $R/I$ by the degree $j$ monomials in the generators. Letting $k$ grow gives $L\ge2^f$.

Under small generic perturbation an isolated zero contributes its local length in simple points, by conservation of local intersection number for a square holomorphic system. Use disjoint neighbourhoods in complete distance data for the distinct classes and the same slice for both representatives of any one class. Each nearby generic class can contribute at most two points there. This gives the sum, including when the special fibre has other components. In a hyperplane all $n$ normal velocities preserve lengths to first order, and the normal parts of trivial motions form the $d$-dimensional space of affine functions on the hyperplane. Thus $f\ge n-d$.
\end{proof}
The hyperplane bound is attained by repeated additions of vertices with $d$ earlier neighbours starting from a $d$-simplex. Take generic hyperplane coordinates. After fixing the first $d$ vertices, at each step the $d$ centres span the hyperplane, so the new vertex is uniquely determined there and has zero normal displacement, even over $\C$. At generic full-dimensional data each step instead gives two choices. In dimension two Theorem~\ref{length} shows that the contribution of one generic line placement attains the local bound for \emph{every} Laman graph.

\section{Geodesics and iterated cones}
On the complex sphere $p^\T p=1$ take the edge measurements $p_i^\T p_j$ and count up to $O(3,\C)$. Dewar and Grasegger \cite[Theorem 1.1]{DG} prove that the complex spherical count is at least the complex Euclidean count. We obtain the real bound and identify the local contribution.
\begin{corollary}\label{sphere}
For generic positions on a great circle of a Laman graph the local multiplicity with one edge fixed is $2^{n-2}$. The same holds at a generic geodesic placement in the hyperbolic plane. In each geometry a nonempty open set of real data gives at least $2^{n-3}$ real classes for $n\ge3$, with equality for successive two-neighbour additions.
\end{corollary}
\begin{proof}
Use coordinates $p_i=(\sqrt{1-h_i^2}\cos(\theta_i+u_i),\sqrt{1-h_i^2}\sin(\theta_i+u_i),h_i)$ and fix the first two vertices as before. For $f=ij$, the linear term is $-\sin(\theta_j-\theta_i)u_f$, and the transverse quadratic is
\[
 h_i h_j-\tfrac12\cos(\theta_j-\theta_i)(h_i^2+h_j^2).
\]
Set $x_i=\tan\theta_i$ and $h_i=y_i\cos\theta_i$. Dividing the quadratic by $\sin(\theta_j-\theta_i)$ gives
\[
 -\frac{(y_j-y_i)^2}{2(x_j-x_i)}
 +\frac12\left(\frac{x_j y_j^2}{1+x_j^2}-\frac{x_i y_i^2}{1+x_i^2}\right).
\]
The last term telescopes around every cycle. For the future unit hyperboloid take $p_i=(\sqrt{1+h_i^2}\cosh(\theta_i+u_i),\sqrt{1+h_i^2}\sinh(\theta_i+u_i),h_i)$ with pairing of signs $(+,-,-)$. The linear term is $\sinh(\theta_j-\theta_i)u_f$ and the quadratic is $\cosh(\theta_j-\theta_i)(h_i^2+h_j^2)/2-h_i h_j$. Put $x_i=\tanh\theta_i$ and $h_i=y_i\cosh\theta_i$. After division by $\sinh(\theta_j-\theta_i)$ the result is
\[
 \frac{(y_j-y_i)^2}{2(x_j-x_i)}
 +\frac12\left(\frac{x_j y_j^2}{1-x_j^2}-\frac{x_i y_i^2}{1-x_i^2}\right).
\]
Thus in both cases the reduced quadrics are $Q_x$ times a nonzero scalar. We can put all $x_i$ in $(-1,1)$ by scaling, which rescales $Q_x$ by a common factor. The preceding elimination and real smoothing proofs apply. The stabiliser of the two fixed points consists of identity and reflection for a nondegenerate span. A new vertex subject to two generic inner products is the intersection of a line with the quadric.
\end{proof}

\begin{corollary}\label{cones}
For $k\ge1$ join $G$ to a clique on $k$ new vertices, adding every edge between the two sets. In $\R^{k+2}$ this graph has an open set of data with at least $2^{n-3}$ real congruence classes.
\end{corollary}
\begin{proof}
The clique spans a $(k-1)$-plane. Its edge lengths fix the simplex up to congruence. Subtracting squared distances to the new vertices determines each old vertex's orthogonal projection onto that plane, and the remaining equation its normal radius. For positive radii the unknowns are unit vectors in a common three-space. Each old squared length prescribes one inner product, independently and affinely with nonzero slope. Choose the projections and radii arbitrarily near fixed interior values and use the spherical open set for the inner products. The remaining congruences act by the full orthogonal group of that three-space.
\end{proof}

\section{A question}
The construction accounts for the entire local multiplicity. The global degree can be larger, as it is for the triangular prism. Jackson and Owen describe a class of graphs built by quadratically solvable gluings for which equality holds \cite[Theorem 9.1]{JO}.
\begin{question}
Which Laman graphs have $c_2(G)=2^{n-3}$? Equivalently, for which graphs do all complex realisations with one edge fixed converge to the line placement as generic data tend to its generic collinear data?
\end{question}


\begin{thebibliography}{9}
\bibitem{Cap} J. Capco, M. Gallet, G. Grasegger, C. Koutschan, N. Lubbes and J. Schicho, The number of realizations of a Laman graph, SIAM J. Appl. Algebra Geom. \textbf{2} (2018), 94--125.
\bibitem{C} O. Clarke, S. Dewar, D. Green Tripp, J. Maxwell, A. Nixon, Y. Ren and B. Smith, A tropical approach to rigidity: counting realisations of frameworks, \href{https://arxiv.org/abs/2502.10255}{arXiv:2502.10255}.
\bibitem{DG} S. Dewar and G. Grasegger, The number of realisations of a rigid graph in Euclidean and spherical geometries, Algebr. Comb., \href{https://doi.org/10.5802/alco.390}{doi:10.5802/alco.390}.
\bibitem{DNS} S. Dewar, A. Nixon and B. Smith, The $d$-dimensional realisation number of a rigid graph, \href{https://arxiv.org/abs/2602.20766}{arXiv:2602.20766}.
\bibitem{JO} B. Jackson and J. C. Owen, Equivalent realisations of a rigid graph, Discrete Appl. Math. \textbf{256} (2019), 42--58. Conjecture 10.3 in \href{https://arxiv.org/abs/1204.1228}{arXiv:1204.1228}.
\bibitem{L} G. Laman, On graphs and rigidity of plane skeletal structures, J. Engrg. Math. \textbf{4} (1970), 331--340.
\end{thebibliography}
\end{document}